\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tikz,microtype}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Shellsort below Pratt's worst-case bound},pdfauthor={Obinna Okechukwu}}
\definecolor{sea}{HTML}{006965}
\definecolor{rust}{HTML}{A04416}
\definecolor{ink}{HTML}{172E42}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Shellsort below Pratt's worst-case bound}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Shellsort sorts an array in a sequence of passes. For each gap $g$ in a fixed list, it runs insertion sort on each subsequence of elements spaced $g$ positions apart. In 1971 Pratt showed that the gaps $2^i3^j$ in decreasing order give $O(n(\log n)^2)$ comparisons in the worst case. Plaxton, Poonen and Suel proved a lower bound of $\Omega(n(\log n/\log\log n)^2)$ for arbitrary gap lists, and Poonen suggested that Pratt's bound might be optimal.

We show that Pratt's bound can be improved by an unbounded factor when the gaps need not decrease. For each $n$ we construct a fixed list of gaps for which Shellsort with straight insertion sort makes $O(n(\log n)^2/\log^{(5)}n)$ comparisons on every permutation of $n$ distinct keys, where $\log^{(5)}$ is the fivefold iterated logarithm. Whether a similar saving is possible with decreasing gaps remains open. The construction is of theoretical interest only.

The list is built recursively. Once the array is sorted at two coprime spacings, we replace the larger spacing by a smaller one by sorting interleaved subarrays. Each subarray inherits two orders from the parent array. The analysis follows a single input through the recursion and tracks how strongly nearby ranks concentrate in the same residue class. We prove a bound from one level to the next that forces this concentration to be small on average at the leaves. This limits the number of inversions the final passes must remove and allows us to use fewer passes than Pratt's construction.
\end{abstract}

\noindent\textbf{Keywords.} Shellsort, worst-case comparisons, insertion sort, increment sequences, sorting networks.

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 68P10. Secondary 68W40, 05A05.

\section{Introduction}\label{sec1}
Pratt's construction for Shellsort uses every gap $2^i3^j<n$ in decreasing order. It controls the worst case one pass at a time. When the pass at gap $g$ begins, the array is already ordered at $2g$ and $3g$. A key can pass at most one smaller successor in its chain. This gives linear cost per pass, but there are $\Theta((\log n)^2)$ passes. Even a sorted input pays for the scans.

Can one use fewer passes and still control the work on the worst input? A difficulty is that a pass with many possible inversions may be cheap on the particular input left by earlier passes. Summing individual worst cases loses this information. We construct a sequence in which expensive passes are allowed and bound their total cost along each execution.

\subsection{The comparison bound}
All logarithms are base two unless a base is indicated. Write $x_+=\max(x,0)$ and $\log^{(k)}$ for $k$ applications of $\log$. Positions and ranks on $n$ distinct keys are $0,\ldots,n-1$, with the smallest key of rank zero. A list of positive integers, also called a \emph{word}, may depend on $n$ and is fixed before the input permutation is given. The list may have increases. An $h$-pass applies straight insertion sort separately to the chains
\[
r,\ r+h,\ r+2h,\ \ldots < n,\qquad 0\le r<h .
\]
An array is \emph{$h$-sorted}, or \emph{ordered at $h$}, if each such chain is increasing. Adaptivity refers to the comparisons in insertion sort. The choice of gaps is deterministic and independent of the keys. We count comparisons of keys, including the final unsuccessful comparison in an insertion whenever that comparison occurs. The cost of generating a table of gaps is outside this comparison model.

A nonempty chain of length $\ell$ with $I$ inversions takes at most $I+\ell-1$ comparisons. Each entering inverted pair crosses once when its later key is inserted. A larger key shifted past that key accounts for one successful comparison. Each insertion after the first key makes at most one further comparison. In particular a pass at $h<n$ costs at least $n-h$ comparisons on every input, because each noninitial insertion makes at least one.

Define
\[
F(n)=\min_{\text{sorting words }W}\ \max_{\pi\in S_n}
                  \operatorname{comp}(W,\pi).
\]
\begin{theorem}\label{main}
For straight insertion on the chains of a fixed, possibly nonmonotone gap sequence,
\[
                 F(n)=O\!\left(\frac{n(\log n)^2}{\log^{(5)}n}\right).
\]
In particular $F(n)/(n(\log n)^2)\to0$.
\end{theorem}

The distinction between an unrestricted gap list and a decreasing one is essential to the scope of the theorem. The construction runs many copies of one list at different spacings. Between copies the gap can increase. We do not know whether the same saving is possible with decreasing gaps. The parameter sizes also preclude any claim of a practical improvement.

\subsection{Previous work and the order of the quantifiers}
Shell introduced the algorithm in 1959~\cite{shell}. Pratt's thesis~\cite{pratt} gives the two-generator construction above. Lemma~\ref{l2.2} recalls its proof because that construction will finish each of our recursive calls. In the opposite direction, the work of Plaxton, Poonen and Suel~\cite{pps}, Poonen~\cite[Theorem~4]{poonen} and Plaxton and Suel~\cite{ps} gives
\[
                 F(n)=\Omega\!\left(n\left(\frac{\log n}{\log\log n}\right)^2\right).
\]
In Poonen's model~\cite[\S2]{poonen} the list may depend on $n$ and its gaps may increase. Straight insertion satisfies the hypotheses. Each shift compares neighbors along a chain, a pass at $g<n/2$ uses at least $n-g$ comparisons, and Lemma~\ref{l2.1} gives persistence of earlier orders. Poonen~\cite[\S11]{poonen} suggested that Pratt's order was probably optimal. Sedgewick~\cite[\S\S3, 6]{sed} also discussed the gap between the bounds. Theorem~\ref{main} rules out this prediction in the unrestricted model. The ratio between our upper bound and the lower bound still grows as $(\log\log n)^2/\log^{(5)}n$.

\step{Fixed networks.}
Cypher~\cite{cypher} proved a size lower bound of $\Omega(n(\log n)^2/\log\log n)$ for Shellsort networks with decreasing increments. A recent preprint~\cite{oke} gives $\Omega(n(\log n)^2)$ for arbitrary increment order when each network pass must sort its chains on every input reaching it. A network fixes all its comparisons. In our setting the list alone is fixed. If $x_j(\pi)$ is the comparison count in pass $j$, the distinction relevant to our proof is
\[
         \max_\pi\sum_j x_j(\pi)\ \le\ \sum_j\max_\pi x_j(\pi).
\]
Only the left side charges every pass to the same input. We will have to keep that input fixed even while averaging over many different recursive calls.

\step{Other restrictions and other averages.}
Long~\cite{long} studies decreasing tables with a pass budget, and Zhao and Ni~\cite{grid} study full product grids. Pang considers the mean over permutations~\cite{mean} and also constructs a distribution on tables giving $\Theta(n\log n)$ expected comparisons for each fixed permutation~\cite[Theorem~1.1]{random}. In the latter result the input is fixed before the table is drawn, so different tables can be expensive on different inputs.

\subsection{A uniform problem with two known orders}
We may end sorting words at the first gap one. An input with just one adjacent inversion forces every universal sorting word on $n\ge2$ to contain that gap. For a word $W$ acting on $N\ge1$ keys let $X(W)$ count all entering chain inversions, summed over passes, each computed on the actual array at that pass. Define the price per key by the upper bound
\begin{equation}\label{e1}
\mathcal C(W)=|W|+X(W)/N,\qquad
           \operatorname{comp}(W)\le N\mathcal C(W).
\end{equation}
In particular every exchange has weight one. The first term allows a complete scan in every pass.
We write $\mathcal C(W)$ and $X(W)$ with the input understood. For $A,B$ coprime, knowing both orders rules out inversions at distances at least $AB$. The following result asks how cheaply one can finish from this information alone.
\begin{theorem}\label{two}
For every $\epsilon>0$ there are positive integers $r,s$ and a single word $W$ ending in $1$ such that, with $A=3^r$ and $B=2^s$, the word sorts every nonempty finite array ordered at $A$ and $B$ at price
\[
                    \mathcal C(W)\le\epsilon\log A\log B .
\]
\end{theorem}
The product of logarithms is the relevant unit of cost. At each $Q=A^iB^j<n$, in decreasing order of $Q$, run $W$ with every gap multiplied by $Q$. Earlier calls supply orders $AQ$ and $BQ$, so each residue class modulo $Q$ meets the hypotheses. There are asymptotically $(\log n)^2/(2\log A\log B)$ calls for fixed $A,B$. Thus even the qualitative theorem suffices to save an unbounded factor. Section~\ref{sec9} tracks the dependence of $A,B$ on the saving.

\subsection{How the two orders alternate}
Suppose the array is ordered at $a$ and $v$, with $v$ very large compared with $a$. Choose $b$ small compared with $a$. To replace order $v$ by a smaller order $w$, arrange
\[
bw=v+\lambda a,\qquad 2v\le bw<2v+ab.
\]
The order $bw$ follows by addition without a pass. Within a residue modulo $w$ we have orders $b$ and $a$. Thus the old small order becomes the next large one. The extra distance $\lambda a$ has a second use. For instance, from $x$ one can take $\lambda$ steps of length $a$ and then a step of length $v$ to reach $x+bw$. Every intermediate key must have rank between those of the two endpoints. Several steps force a rectangle of sites.

What matters is how many keys from a short interval of ranks occur in one column. This count can be large on an arbitrary input. We shall compare it with the corresponding counts inside the residue classes that we actually have to sort. As the parent rank interval doubles, how quickly can its intersection with a residue class grow? The rectangle gives a square-root bound over a range of sizes. On a logarithmic scale this is a line of slope one half. It lets us use two successive parent scales for the same local scale.

A second copy might seem wasteful when estimating a sum. Here each scale ordinarily contributes a linear term and a constant term from a tangent line. Two copies of the linear term suffice to bound the whole contribution, so that the constant term can be dropped. Section~\ref{why} explains how this produces a cubic decrease. The argument in Section~\ref{sec4} has to justify the comparison even though the number of second copies depends on the sampled site.

\section{Orders and the transport of a sample}\label{sec2}

\subsection{Persistence and finishing}\label{sec2.1}

Knuth's persistence theorem~\cite[\S5.2.1, Theorem~K]{knuth} lets us build the list one order at a time. The threshold proof will also give us a useful way to represent a pass.

\begin{lemma}[Persistence of orders]\label{l2.1}
Every $q$-pass preserves every previous order $a$.
\end{lemma}
\begin{proof} Extend the array to the integer line by increasing keys on both sides, with all left keys smaller and all right keys larger than the original ones. This preserves the given order. At a threshold assign bit zero to small keys and one to the others. On each $q$-chain the bits have a constant zero tail on the left and a constant one tail on the right. Sorting the bits amounts to sorting a finite interval containing the disorder. Enlarging that interval within the constant tails has no effect.

Such sorting is coordinatewise monotone. For two bit arrays use a common finite interval on each chain and note that the number of zeros in an interval cannot decrease when its bits are decreased. Sorting all chains commutes with translating the array, since translation just relabels the chains and their indices. Compare the bits with their translate by $a$. The pointwise inequalities expressing $a$-order survive. Thresholding commutes with sorting real keys on a finite chain, and no exterior key moves. Applying the conclusion at all thresholds proves the lemma. \end{proof}

\begin{lemma}[Addition and Pratt finishing]\label{l2.2}
Orders add. If $a,v$ are coprime orders, all distances at least $av$ are ordered. Whenever all distances at least an integer $D\ge2$ are ordered, the word of distinct gaps $2^i3^j<D$ with $i,j\ge0$, in decreasing order, finishes at price at most $2(1+\log D)^2$.
\end{lemma}
\begin{proof} Two increasing steps imply increase over their sum, and all intermediate sites are in the array. For a distance $d\ge av$ choose $0\le j<a$ with $jv\equiv d\bmod a$. Then $d-jv\ge0$ is a multiple of $a$.

At a finishing gap $g$, each of $2g$ and $3g$ is either at least $D$ or a larger member already processed. Both orders persist. Each integer $k\ge2$ is a sum of twos and threes. Hence among successors in a $g$-chain only the immediate successor can be inverted. The price per pass is at most two and there are at most $(1+\log D)^2$ passes. Gap one sorts.

For Pratt's full list take $D=n$. Conversely, for sufficiently large $n$ the choices $0\le i\le(\log n)/4$ and $0\le j\le(\log n)/(4\log 3)$ give $\Omega((\log n)^2)$ distinct gaps at most $\sqrt n$. Each pass costs at least $n-\sqrt n$ comparisons. This proves the stated order for that list. \end{proof}

\subsection{Rank cuts as column boundaries}\label{sec2.2}

At the cut before rank $t$ call ranks $0,\ldots,t-1$ small. In an $a$-sorted array write
\[
F_c(t)=\#\{\text{small keys in column }c\bmod a\},
 \qquad x_c(t)=c+aF_c(t),\qquad 0\le c<a .
\]
Then $\sum_c F_c(t)=t$, and $x_c$ is the first site that is not small in the extended column. Indices on columns are reduced modulo $a$. For the bits at a fixed cut, $q$-order is equivalent to
\[
x_d\le x_c+q,\qquad d=(c+q)\bmod a .
\]
In fact a large bit at a site forces a large bit at its $q$-successor exactly when the boundary inequality holds. The assertion for keys follows by taking all integer cuts.

We need the effect of the same pass at two different cuts. Sorting each binary array by its own sequence of exchanges would make it hard to compare the two results. Instead we fix a sequence of operations on columns, including operations that may leave a particular cut unchanged.

\begin{lemma}[Common sweeps]\label{l2.3}
For a $q$-pass one can use a single finite list of column operations for all the integer cuts. For $d\ne c$ the operation is
\begin{equation}\label{e2}
(x_c,x_d)\longmapsto
       \big(\max(x_c,x_d-q),\ \min(x_c+q,x_d)\big).
\end{equation}
For $d=c$ use the identity.
\end{lemma}
\begin{proof} When $x_d>x_c+q$, the inverted binary neighbors from $c$ to $d$ start exactly at the sites of column $c$ in $[x_c,x_d-q)$. Their partners form a segment at the upper end of the small prefix of column $d$. Switching these disjoint pairs gives \eqref{e2}, leaves both columns ordered, and uses only sites inside the array. When the inequality is reversed there is nothing to switch.

Sweep through $c=0,\ldots,a-1$ in that order. Each nonidle sweep reduces the sum of the positions of the finite small keys by at least one. This sum is between zero and $N(N-1)/2$. A completely idle sweep means all the inequalities hold. Consequently $1+N(N-1)/2$ sweeps suffice simultaneously for all cuts. Fewer are sufficient if every cut has already stabilized. The sorted binary chains are unique, so the resulting cuts are exactly the cuts of the actual insertion pass. The sweeps are a representation used in the proof. The algorithm still uses straight insertion. \end{proof}

\subsection{The coupling}\label{sec2.3}

The next lemma deliberately allows the literal sampled key to change. It keeps exactly a rank bin and, within each pass, a residue. Its additional property is that at each interpolation point the probabilities attached to the columns are permuted.

Following a single key would retain its rank, but it would give no reason for the conditional column probabilities to be permuted. Sampling afresh at every pass would lose the residue of the starting site. Interpolation lets us impose the two conditions together.

\begin{lemma}[Transport at common bin boundaries]\label{l2.5}
Fix an $a$-sorted input, a finite word, and a partition of the ranks into consecutive bins of a common integer width $d_0$ dividing $N$. There is a joint sample at all pass boundaries with the following properties.

\begin{enumerate}

\item At every boundary its site is uniform on the $N$ sites.
\item The actual rank of its key always belongs to the same bin.
\item The displacement in a $q$-pass is a multiple of $q$.
\item One may first choose $t$ uniformly in $[0,N)$ and, given $t$, choose an initial column $i$ with probability $\pi_i$ equal to its fraction of the ranks in the bin containing $t$. At each later pass boundary and fixed $t$ outside a finite exceptional set, the current column is a permutation of $i$ determined without knowing the sampled $i$.

\end{enumerate}
\end{lemma}
\begin{proof} At the initial bin endpoints take the true counts and join consecutive values of each $F_c$ linearly. Use $\widehat F_c$ for the interpolated functions and their successive transforms. In a bin the initial slopes are $\pi_c$. They sum to one. Apply the common sweeps of Lemma~\ref{l2.3} to the functions, pointwise, starting each pass from the transformed curves of the previous one. In count coordinates, with $k=(c+q-d)/a$ an integer, \eqref{e2} becomes
\[
(\widehat F_c,\widehat F_d)\longmapsto
    \big(\max(\widehat F_c,\widehat F_d-k),
         \min(\widehat F_c+k,\widehat F_d)\big).
\]
\step{Finite refinement.}Refine the current partition into pieces on which all functions are affine. On any one piece the difference $\widehat F_d-k-\widehat F_c$ is affine. Unless it vanishes identically it adds at most one interior breakpoint. In the identical case choose the identity throughout that piece. Thus after each operation there is still a finite partition, and on each open piece the operation either keeps the two functions or exchanges them with integer shifts. The transforms are continuous and nondecreasing since minima and maxima preserve these properties. Their sum at parameter $t$ is $t$. Each piece's derivative vector is permuted. There are finitely many operations through the whole word, so the common refinement over all operations is finite.

\step{The label and the site.}At the chosen $t$, transport the label $i$ by the permutation decisions of these operations. The decisions depend on the functions and $t$ alone. By induction, the conditional probability of the label now being $c$ is exactly $\widehat F'_c(t)$. Read the site
\begin{equation}\label{e4}
c+a\lfloor\widehat F_c(t)\rfloor .
\end{equation}
On a switch from $c$ to $d$ the carried value increases by $k$. The site changes by $d-c+ak=q$. A switch in the other direction gives $-q$. Summing these changes establishes the displacement assertion.

\step{Exact marginals.}At each original bin endpoint the values after a pass are the true integer counts, by induction on passes using the common sweeps. We require no sorting property at the interpolated interior points. In a bin $[u,v)$ the probability of drawing a parameter there and reaching site $c+a\ell$, multiplied by $N$, is
\[
\int_u^v \widehat F'_c(t)
                      \mathbf1_{\{\ell\le\widehat F_c(t)<\ell+1\}}\,dt .
\]
It equals the total rise of $\min(1,\max(0,\widehat F_c-\ell))$ on this bin, by adding rises on its linear pieces. Thus it is one if $F_c(u)\le \ell<F_c(v)$ and zero otherwise. Since the actual array is $a$-sorted at the pass boundary, these are exactly the sites of column $c$ with ranks in $[u,v)$. Each site receives mass $1/N$ from exactly its correct bin. This proves all four assertions. \end{proof}

\begin{lemma}[Growth of a column fraction]\label{tail}
Use the sample of Lemma~\ref{l2.5}. Write $\pi$ for the initial fraction of the sampled bin supplied by the sampled column. Fix a later pass boundary and any fixed partition into unions of the initial bins. Let $f$ be the fraction of the enclosing part supplied by the current column. Then
\begin{equation}\label{fraction}
 \Pr\{f>2^u\pi\}\le 2^{-u}\quad(u\ge0),\qquad
 \mathbb E(\log(f/\pi))_+\le 2.
\end{equation}
\end{lemma}
\begin{proof}
Condition on the interpolation parameter $t$. Its original bin and the enclosing part are now fixed. Write $f_c$ for the current fractions in that part and $\sigma$ for the permutation of labels at $t$. The conditional probability of the event is
\[
 \sum_{i:\ f_{\sigma(i)}>2^u\pi_i}\pi_i
 \le 2^{-u}\sum_i f_{\sigma(i)}=2^{-u}.
\]
The fractions $f_c$ are actual counts divided by the part size. They need not equal the slopes at $t$. It is the permutation of the initial slopes that allows the sum on the right to use each fraction once. Integrate over $t$ and sum the tail at nonnegative integers to get the second bound.
\end{proof}
\step{Finite form.}Write $z=(t-u)/d_0$ in a bin. Each affine piece throughout the calculation has form $j+kz$ with integer $j$ and $0\le k\le d_0$ integral. This holds initially and survives every interchange and integral shift. Every nontrivial intersection, and every change of a floor on a nonconstant piece, has denominator at most $d_0$ in lowest terms. Put $H=\operatorname{lcm}(1,\ldots,d_0)$. Choosing a bin uniformly and then a uniform midpoint $(2j+1)/(2H)$ for $0\le j<H$ gives exactly the same joint law of all labels and sites when the initial label is drawn with probabilities $\pi_i$. Indeed each joint outcome at fixed initial label is constant on the open mesh intervals. This makes the entire coupling a finite probability experiment.

Figure~\ref{fig:slopes} shows how one column can send its mass to several columns even though each individual parameter sees just a permutation.

\step{Example.}For $a=3$ the gap $2$ sends
\[
(0,1,4,2,5,6,3,7)\longmapsto(0,1,3,2,4,6,5,7).
\]
The first four ranks have column counts $(3,1,0)$ before and $(2,1,1)$ after the pass. In this bin the initial curves are $(3z,z,0)$. In column order $0,1,2$, their new slopes with respect to $z$ are $(3,1,0)$ until $1/2$, $(1,3,0)$ until $2/3$, then $(1,0,3)$. Their integrals give $(2,1,1)$. At $z=3/5$ an initial label zero moves from site $3$ to site $1$. The represented rank changes from $2$ to $1$. Its parity and bin survive. This is the distinction between a permutation of slopes at each $z$ and a permutation of the bin's total counts.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=9cm,y=.66cm,font=\small]
\foreach \y/\lab in {2/0,1/1,0/2}{
 \node[left] at (-.01,\y) {column $\lab$};
 \draw[ink!30] (0,\y-.4) rectangle (1,\y+.4);
}
\foreach \a/\b/\r/\s/\t in {0/.5/3/1/0,.5/.666667/1/3/0,.666667/1/1/0/3}{
 \foreach \y/\f in {2/\r,1/\s,0/\t}{
 \ifnum\f=3 \fill[sea!21] (\a,\y-.39) rectangle (\b,\y+.39);\fi
 \node at ({(\a+\b)/2},\y) {$\f$};
 }}
\foreach \x/\f in {0/0,.5/{1/2},.666667/{2/3},1/1}{
 \draw[ink!65] (\x,-.52)--(\x,2.52);
 \node[below] at (\x,-.52) {$\f$};}
\node[right] at (1.02,-.78) {$z$};
\foreach \y/\f in {2/2,1/1,0/1} \node at (1.105,\y) {$\f$};
\node at (1.105,2.96) {count};
\node at (.5,2.96) {slopes after the pass};
\end{tikzpicture}
\caption{The shaded slope starts in column zero. After the pass its destination depends on $z$. Each vertical slice is a permutation of $(3,1,0)$, while integrating along the rows gives the new counts $(2,1,1)$.}\label{fig:slopes}
\end{figure}

\section{The recursive construction}\label{sec3}

\subsection{A word valid for all lengths}\label{sec3.1}

A call with parameters $(a,V)$ receives an array with those two coprime orders. It must sort it. Write
\[
p=\lceil\log a\rceil,\qquad L=\lceil\log V\rceil.
\]
The scale of its price will be $pL$. The construction of a call is independent of its length. Sorting all residues modulo $w$ by one local word means multiplying each of its gaps by $w$ and running the resulting word once. Indeed positions $r+wk$ in the residue have local index $k$, so the chains at a local gap $g$ are exactly the corresponding chains at the physical gap $wg$.

We call the residue classes sorted in parallel \emph{sheets}. Equal lengths will let us choose a sheet uniformly by choosing a uniform site. A padding argument is needed because the statement of Theorem~\ref{two} allows even an array shorter than a single gap.

\begin{lemma}[Padding]\label{l3.1}
In estimating the price at the root of any fixed finite tree of such calls, we may require that all sheets in each simultaneous operation have equal lengths. We may also require divisibility at each node by any prescribed positive integer.
\end{lemma}
\begin{proof} For each path take the product of its sheet spacings, multiplied by the required divisor at the end of the path. Include every initial subpath. There are finitely many such products since all gap parameters are fixed. If the root length is a multiple of a common multiple of the products, induction gives the required divisibilities and equal sheet lengths.

Concatenate enough copies of the given input to obtain this length, using disjoint increasing ranges of ranks. The initial orders hold across copies. Each chain in a pass intersects the copies in order, and all keys in each intersection precede in value all keys in the next one. Hence no inversion crosses copies. Within each copy the local chains are exactly its own chains, possibly with relabeled residues. This remains true after each pass. Thus $X$ and the length increase by the same factor and \eqref{e1} is unchanged. The actual unsuccessful comparisons need not multiply by that factor, which is why we transfer the price \eqref{e1}. \end{proof}

Henceforth, for the distributional estimates, require at each call a length divisible by $2^{L+2p}$ in addition to equal lengths of its simultaneous sheets. This suffices for every rank partition below. We return to general lengths only after bounding the root price.

\subsection{Measuring concentration}\label{sec3.2}

Consider an interval of nearby ranks. If one column supplies many of its keys, two keys with little difference in rank can still be far apart in position. The quantity below measures the excess of that column over its share under equal division. We sample a key so that a column carrying twice as many keys is tested twice as often. We sample the logarithm of the bin width uniformly because the gaps at the last level decay geometrically.

Let $I_s(t)$ be the unique half-open interval of length $2^s$ with endpoints multiples of $2^s$ containing $t$. For an integer rank this means its dyadic bin. If a sample is at site $x$ whose key has rank in $I$, define
\[
C_g(I;x)=\#\{y:y\equiv x\bmod g,\ \operatorname{rank}(y)\in I\}.
\]
We suppress $x$ when it is the sampled site. The rank used here is always the rank in the current call's set of keys. It is fixed for that key throughout the call. A child uses ranks within its own set.

At entry choose a uniform site and independently a uniform integer scale $0\le s<L$. Take $I_s$ at the rank of its key and define
\begin{equation}\label{e5}
Z=\frac{(\log(aC_a(I_s)/2^s))_+}{p},\qquad
 \Phi(z)=z-\frac{z^2}{4},\qquad
 \mu=\mathbb E\Phi(Z).
\end{equation}

The logarithm turns ratios into differences that can cancel between stages. The quadratic term is chosen for its tangent lines. We shall be able to omit the intercept of the tangent on a positive fraction of the child scales.

The expression for $Z$ compares the frequency of the sample's column in its bin to the uniform frequency $1/a$. When the bin contains only keys from that column, the numerator is $\log a$. When all columns have equal counts it is zero. We have $0\le Z\le1$ and $3Z/4\le\Phi(Z)\le Z$.

\subsection{From two orders to a new pair}\label{sec3.3}

To obtain a new order $w$, it would suffice to make $bw$ a known distance. We insist on more. Requiring $bw\ge2v$ leaves a multiple of $a$ of length at least $v$ between the two distances. It will force a long run of sites into a short rank interval in Lemma~\ref{l4.3}. The upper bound on $bw$ keeps the number of stages small.

Choose $b$ coprime to $a$ and let $h=\lceil\log b\rceil$. Throughout the analysis of a recursive stage assume
\begin{equation}\label{e6}
h\ge64,\qquad h^3\le p\le h^4,\qquad L\ge p^3 .
\end{equation}
Begin with $v_0=V$. Set $q_j=\lfloor\log v_j\rfloor$. For as long as $q_j\ge4p$, take the least integer $M_j\ge2v_j$ congruent to $v_j$ modulo $a$ and divisible by $b$. In any $ab$ consecutive integers there is one such solution, since the multiples of $b$ visit every residue modulo $a$. Set
\begin{equation}\label{e7}
\begin{gathered}
     M_j=v_j+\lambda_j a=bw_j,\qquad v_{j+1}=w_j,\\
     2v_j\le M_j<2v_j+ab<3v_j.
 \end{gathered}
\end{equation}
The last inequality follows from $ab\le 2^{p+h}<2^{4p}\le v_j$. The integer $\lambda_j\ge v_j/a$. Since $\gcd(a,M_j)=\gcd(a,v_j)=1$, induction shows $\gcd(a,w_j)=1$. From $b/3<v_j/w_j\le b/2$, taking logarithms and allowing for floors gives
\begin{equation}\label{e8}
h-4\le q_j-q_{j+1}\le h .
\end{equation}
At stage $j$ the sheets are the residue classes modulo $w_j$. The call at stage $j$ sorts all the sheets by one word for $(b,a)$. This is a legitimate recursive request. The order $bw_j=M_j$ holds by addition, and $aw_j$ is a multiple of $a$. Thus the sheets have both required local orders before this word starts. Sorting them produces order $v_{j+1}$, and the order $a$ persists.

Let $J_0$ be the number of stages. The terminal test gives $q_{J_0}<4p$. In particular $q_{J_0}\le4p-1$ and $v_{J_0}<2^{4p}$. Since $a\le2^p$, the coprime orders imply all distances at least $2^{5p}$ are ordered. We use the slightly larger cutoff $D=2^{5p+1}$ in Lemma~\ref{l2.2}. The finishing price is at most $2(5p+2)^2\le72p^2$. The terminal log gap is positive by \eqref{e8}, so $J_0\le L/(h-4)$.

The sampling used to estimate the price plays no role in generating the gaps. The pseudocode takes $b$ and a word for $(b,a)$ as given. Section~\ref{sec7} supplies the word at the last level.

\begin{verbatim}
Word(a, V, b, child word for (b, a))
    p = ceil(log2(a))
    v = V
    while floor(log2(v)) >= 4p
        take the least M >= 2v with b dividing M and a dividing M-v
        w = M / b
        append the child word with every gap multiplied by w
        v = w
    append the Pratt finishing word below 2^(5p+1)
\end{verbatim}

\subsection{One level of the recursion}\label{walk}

Before estimating the cost, consider how one stage changes the problem. Take $a=7$, $V=101$ and $b=4$. We use small numbers to illustrate the arithmetic in \eqref{e7} and carry out two stages by hand. We ignore the stopping test and the size assumptions in \eqref{e6} for this example only.

\step{Two stages.}At the start we can move forward by $7$ or by $101$ and know that the key increases. We want to sort at a smaller distance $w$. If $4w$ is already ordered, the work can be left to a child that knows orders $4$ and $7$. Indeed, four steps in the child give the known distance $4w$, and seven give a multiple of $7$. The least admissible distances in the first two stages are
\[
\begin{aligned}
 M_0&=101+17\cdot7=220=4\cdot55,\\
 M_1&=\phantom{1}55+11\cdot7=132=4\cdot33.
\end{aligned}
\]
The first stage sorts the $55$ sheets at spacing $55$. The next sorts $33$ sheets at spacing $33$. They use the same local word, with different multipliers. The old order $7$ is now the \emph{larger} of the child's two orders.

\step{One bin, two counts.}Fix a bin of $1024$ consecutive ranks. For a concrete count, take an already sorted array, the first bin and site zero. Call the residue of a local index modulo four its \emph{color}. The first sheet contains $19$ keys of the bin at sites $0,55,\ldots,990$. Of these, $5$ have local index divisible by four. They occur at sites $0,220,\ldots,880$. In the second stage the corresponding color count is $8$, at sites $0,132,\ldots,924$. The useful comparison is $8\le19$. The starting count of the second stage may exceed the starting count $5$ of the first.

Why does the comparison survive on an unsorted array? Within the first stage every gap is a multiple of $55$, so the set of keys in each sheet stays fixed. At the next entry a step of $132$ splits into $55+11\cdot7$. If $x$ and $x+132$ have ranks in the bin, so does $x+55$. The same argument for every signed multiple gives an injection from the new color class in the bin into the old sheet in the bin. To use it repeatedly, the sampled site must stay in its sheet during a stage and its rank must stay in the bin. Lemma~\ref{l2.5} provides both properties while keeping the site uniform.
\subsection{The concentration estimate}\label{sec3.4}

Let $Y_*$ be the statistic \eqref{e5} in a child selected by a uniform stage $j$, then a uniform sheet of that stage. Use the sheet's actual input at stage entry. Within it take a uniform site and an independent uniform local scale $0\le m<p$. Its small order is $b$, with denominator $h$ in \eqref{e5}. The number of sheets may vary with $j$. We choose stages uniformly because the comparison cost of each simultaneous sort is an average over its sheets. Pooling all sheets across stages would overrepresent the early stages.

\begin{lemma}[Concentration in the children]\label{l3.2}
For each fixed parent input satisfying the padding convention and \eqref{e6}, and for any fixed local sorting words applied at stage $j$ with all gaps multiplied by $w_j$,
\begin{equation}\label{e9}
 \mathbb E\Phi(Y_*)\le \mu-\mu^3/4+32/h .
\end{equation}
The same inequality holds under a distribution of parent inputs with the same parameters, with $\mu$ averaged over that distribution.
\end{lemma}

\subsection{Why the largest scales count twice}\label{why}
Write $Y_m$ for the concentrations at one sampled child site, indexed by $0\le m<p$. Suppose we can pay for each $Y_m$ once and the largest $pU$ \emph{scales} twice, with the expected sum bounded by $pU$. For the moment take the parent concentration $X$ and the fraction $0\le U\le X$ to be fixed. The tangent to $\Phi$ at $x$ has slope $\tau(x)=1-x/2$ and intercept $x^2/4$. Thus
\[
\Phi(y)\le \tau(x)y+x^2/4,\qquad
   \Phi(y)\le 2\tau(x)y \quad(0\le x,y\le1).
\]
The first bound has slack $(x-y)^2/4$. The second follows from $2\tau(x)\ge1$ and $\Phi(y)\le y$. Use it on the repeated scales to save the intercept there. For fixed $X,U$ the resulting bound on the mean is
\[
\tau(X)U+(1-U)X^2/4
      \le \tau(X)X+(1-X)X^2/4
      =\Phi(X)-X^3/4.
\]
When $X$ and $U$ are random we need the sum estimate weighted by $\tau(X)$, and we must bound the mean excess of $U$ over $X$. Both estimates will have errors of order $1/h$.

There are two questions. Why is it the largest scales that can be repeated? And why does the sum, even with repetitions, cost only $pU$? The first answer comes from the size of a rectangle. The second comes from following a single rank bin as the gap decreases. 

\section{Counting the largest rank scales twice}\label{sec4}
\begin{table}[htbp]
\centering\small
\caption{Quantities in one call. A parent bin has a prescribed size in the parent and a random size in a sampled sheet. Only the latter size enters $r_s$.}\label{notation}
\begin{tabular}{@{}lp{.68\linewidth}@{}}\toprule
Symbol & Meaning \\ \midrule
$a,V,b$ & Initial orders and new small order in the child \\
$p,L,h$ & Rounded-up logarithms of $a,V,b$, respectively \\
$v_j,q_j$ & Current large order and its rounded-down logarithm \\
$w_j,M_j$ & Sheet spacing and color spacing $bw_j$ \\
$e,B,g_e$ & Initial bin scale, width of a block in $q_j$, number of stages in it \\
$s,I_s,J_s$ & Parent scale, parent bin, its interval of local ranks \\
$r_s,u_s$ & Logarithms of the sheet count and the sampled color count in $I_s$ \\
$m,Y_m,d_s$ & Local scale, concentration in a local bin, concentration in $J_s$ \\
$Z,X$ & Parent concentration at a uniform scale and at scale $e$ \\
$H,U$ & Number of repeated scales and fraction $H/p$ \\
$A,S$ & Sums of $Y_m$ with repetitions and of $d_s$ over kept scales, each divided by $p$ \\
\bottomrule\end{tabular}
\end{table}

We prove Lemma~\ref{l3.2} on a fixed execution. Table~\ref{notation} collects the notation. The following elementary estimate will be used both for small cells of a partition and for colors that are rare in their cell.

\begin{lemma}\label{class}
In a partition of $n_0$ objects into at most $k$ classes the class size $C$ of a uniform object satisfies
\[
\Pr\{\log(n_0/k)-\log C>u\}\le2^{-u}\qquad(u\ge0).
\]
\end{lemma}\begin{proof} Indeed the qualifying classes contain at most $k(n_0/k)2^{-u}$ objects in all. Summing such a tail at nonnegative integers bounds the expected positive part by $2$.
\end{proof}

\subsection{Sampling a block of stages}
The rounded logarithm $q_j$ of the large order falls by about $h$ per stage. We group stages over a range much wider than $p$ so that most rank scales traverse the entire window $[q_j-p,q_j+p)$ during the group.

Let $B=p^2$. Choose an integer $e$ uniformly from $4p$ through $L-B-2p$. At the start of the parent call use Lemma~\ref{l2.5} with bins of width $2^e$ for the entire word. With $\pi$ as in Lemma~\ref{tail}, set $X=(\log(a\pi))_+/p$. Independently given $e$, choose a uniform stage $j$ among those with
\[
e+p\le q_j<e+p+B.
\]
At its entry take the transported site. Write $Y_m=(\log(b f_m))_+/h$, where $f_m$ is its local column fraction modulo $b$ in its local dyadic rank bin of size $2^m$. Let $Y=Y_m$ at an independent uniform $0\le m<p$.

\begin{lemma}\label{marg}
For any function $0\le F\le1$ the expectations of $F(X)$ and $F(Z)$ differ by at most $2/p$, and those of $F(Y)$ and $F(Y_*)$ by at most $6/h$.
\end{lemma}
\begin{proof}
The range of $e$ omits $B+6p-1\le2L/p$ scales. Let $g_e$ count the eligible stages. For the second comparison the jumps in \eqref{e8} give
\[
(B-h)/h\le g_e\le1+B/(h-4).
\]
Since $q_0\ge L-1$ and the last stage has $q_j<4p+h$, the loop crosses the whole interval, entering within $h$ of its top. With $R=L-B-6p+1$ choices of $e$ and $J_0\le L/(h-4)$ stages in all, the ratio of stage $j$'s sampling probability to uniform is
\[
\frac{J_0}{R}\sum_{e:\,j\text{ qualifies}}\frac1{g_e}
       \le \frac{L}{h-4}\frac{B}{R}\frac h{B-h}
       \le(1-5/h)^{-1}\le1+6/h .
\]
Here at most $B$ offsets qualify, $R/L\ge1-2/p$ and $2/p+h/B\le1/h$. The positive excess mass is at most $6/h$, hence so is the missing mass. For fixed $e,j$ the site is uniform, giving the required uniform sheet and site.
\end{proof}

\subsection{A rectangle in a rank interval}
Fix $e,j$ and suppress $j$. In the next estimates we average over the path without conditioning on $X$. Thus the site is uniform, and remains uniform in any given intersection of a sheet and a rank bin when conditioned to lie there.

For each integer $s\ge e$ used below let $I_s$ be the dyadic bin of $2^s$ parent ranks containing the sample. It is fixed along the path since $s\ge e$. Its intersection with the sampled sheet is a consecutive interval $J_s$ of local ranks. Color sites by local position modulo $b$, equivalently by residue modulo $M$ within this sheet. Write $J_s(c)$ for the sites of the sampled color $c$ there. Put
\[
r_s=\log|J_s|,\qquad u_s=\log|J_s(c)|,\qquad
 d_s=\frac{(\log b+u_s-r_s)_+}{h}.
\]
Here $d_s$ is a concentration measured on the interval $J_s$. Even for the same site, $Y_m$ uses a different interval, aligned with the local dyadic grid.

\begin{lemma}[Segment and rectangle]\label{l4.3}
In the window $q-p\le s<q+p$, if the sampled color occurs twice or more in $J_s$, then the sampled $a$-column contains at least $v/a$ ranks of $I_s$. In all cases
\begin{equation}\label{rect}
 u_s\le 1+(p+s-q)/2,\qquad r_s\le h+1+(p+s-q)/2 .
\end{equation}
\end{lemma}
\begin{proof}
If the sampled color occurs at least twice, some neighbor $x\pm M$ of the sample $x$ belongs to $I_s$, by $M$-order. The sites $x\pm \ell a$, $0\le \ell\le\lambda$, lie between them in rank since the remaining distance is $v+(\lambda-\ell)a$. Thus the sampled $a$-column contains at least $v/a$ keys of $I_s$.

Figure~\ref{fig:rect} illustrates what happens with more than two occurrences. If a color spans $k\ge1$ steps of length $M$ from its first site $z$ in the interval to its last, then all sites
\[
z+iv+\ell a,\qquad 0\le i\le\min(k,a-1),\quad
                              0\le \ell\le k\lambda
\]
belong to $I_s$. Both the distance traveled and the remainder to $z+kM$ are sums of orders. Reducing modulo $a$ recovers $i$ since $\gcd(a,v)=1$ and $0\le i<a$. The value of $\ell$ is then unique. Since $\lambda\ge v/a$, the rectangle has size at least $k^2v/a$ if $k<a$, and at least $kv$ otherwise. In the first case $k\le\sqrt{2^sa/v}\le2^{(p+s-q)/2}$, and in the second $k\le2^{s-q}\le2^{(p+s-q)/2}$. Thus the number of occurrences $k+1$ is at most $2^{1+(p+s-q)/2}$, also for a singleton. Sum over at most $2^h$ colors to bound $r_s$.
\end{proof}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.9cm,y=.32cm,font=\small,>=Stealth]
\fill[sea!6] (0,0) rectangle (3,9);
\foreach \x in {0,...,3}{\draw[ink!30] (\x,0)--(\x,9);
\foreach \y in {0,...,9}\fill[sea] (\x,\y) circle(1.6pt);}
\foreach \y in {0,...,9}\draw[ink!22] (0,\y)--(3,\y);
\draw[rust,very thick,->] (0,0)--(1,3);
\draw[rust,very thick,->] (1,3)--(2,6);
\draw[rust,very thick,->] (2,6)--(3,9);
\foreach \i in {0,...,3}\fill[rust] (\i,3*\i) circle(2.7pt);
\node[left] at (-.04,0) {$z$};
\node[right] at (3.04,9) {$z+3M$};
\node[above left,rust] at (1,3) {$z+M$};
\draw[<->] (0,-1)--node[below] {step $v$}(1,-1);
\draw[|-|] (3.2,1)--(3.2,2);
\node[right] at (3.22,1.5) {block of $a$-steps};
\node[above] at (1.5,9.6) {$z+iv+\ell a$};
\end{tikzpicture}
\caption{Three steps of length $M$ force every site in the rectangle between the endpoint ranks. Each vertical block of $\lambda_j$ steps of length $a$ is drawn in three parts. The horizontal coordinate counts steps of length $v$, which distinguish columns modulo $a$.}\label{fig:rect}
\end{figure}

\subsection{How many scales can be repeated?}
The upper half of the window guarantees at least $p$ terms. Below $q$ we keep only intervals large enough to make a singleton color unlikely. This also makes the discarded intervals harmless when we truncate the logarithms at $2h$ in Lemma~\ref{pay}.

Keep all $s\ge q$ in the window, and also those $s<q$ with $r_s>2h$. By nesting this is a suffix
\[
q-H,\ldots,q+p-1,\qquad U=H/p.
\]
The bottom scale $q-p$ is discarded since $r_{q-p}\le h+1$. Thus $H<p$, and the scale immediately preceding the suffix always exists.
\begin{lemma}\label{origin}
For fixed $e,j$, $\mathbb E(U-X)_+\le 2/h$.
\end{lemma}
\begin{proof}
At $s=q-k$, $1\le k\le p$, the probability of keeping a singleton color is at most $2^{-h}$ by counting the at most $2^h$ colors in a sheet interval larger than $2^{2h}$. Otherwise, if kept, the segment above gives current column fraction at least $2^k/a$. Since $\pi\le2^{pX}/a$, by \eqref{fraction} with the partition at scale $s$ the probability of this with $k>pX+h$ is at most $2^{-h}$. Let $N_{\rm exc}$ count the kept indices $k>pX+h$. We have bounded its expectation by $2p2^{-h}$ without conditioning on $X$. Since $H\le pX+h+N_{\rm exc}$ pointwise, the desired expectation is at most $h/p+2^{1-h}\le2/h$.
\end{proof}
\subsection{Matching parent and local scales}
List $0,\ldots,p-1$ in order, writing each of the last $H$ entries twice. Align the list with the kept scales. Its entry at index $i$ starting from zero is
\[
m_i=\min\{i,\lfloor(p-H+i)/2\rfloor\},
       \qquad s_i=q-H+i,\quad 0\le i<p+H.
\]
Up to $i=p-H-1$ the minimum is $i$. For $i=p-H+2t$ and $i=p-H+2t+1$ it is $p-H+t$. Figure~\ref{fig:list} displays the change of multiplicity.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.05cm,y=1cm,>=Stealth,font=\small]
\node[left] at (-.45,1.25) {parent $s_i$};
\node[left] at (-.45,0) {local $m_i$};
\foreach \i/\a/\b/\col in {0/{q-2}/0/ink,1/{q-1}/1/ink,2/q/2/ink,3/{q+1}/3/ink,4/{q+2}/4/sea,5/{q+3}/4/sea,6/{q+4}/5/rust,7/{q+5}/5/rust}{
\node at (\i,1.25) {$\a$};
\draw[->,\col] (\i,1)--(\i,.33);
\node[fill=\col!9,minimum width=8mm,text=\col] at (\i,0) {$\b$};}
\end{tikzpicture}
\caption{The list for $p=6$, $H=2$, illustrating only the indexing. The last four parent scales can be paired off because the rectangle bounds the logarithmic length by a line of slope $1/2$. The comparison below shifts all local indices by the same margin.}\label{fig:list}
\end{figure}

\begin{lemma}\label{match}
Except on an event of probability at most $4p^2 2^{-h}$, every index satisfies
\begin{equation}\label{align}
 r_{s_i}+h\le m_i+5h.
\end{equation}
\end{lemma}
\begin{proof}
For fixed $s<t$ in the window condition on the sampled sheet and the larger bin. Its sheet interval splits into at most $2^{t-s}$ cells according to the smaller bin. By Lemma~\ref{class}, $r_t-r_s\le t-s+h$ except with probability at most $2^{-h}$. Take a union bound over fewer than $4p^2$ pairs before choosing the random predecessor $q-H-1$. Since its logarithmic size is at most $2h$, we obtain
\[
 r_{s_i}\le i+1+3h,\qquad r_{s_i}\le h+1+(p-H+i)/2,
\]
where the second estimate is \eqref{rect}. Add $h$ to both estimates and allow one unit for rounding down. Their minimum gives \eqref{align}.
\end{proof}

\subsection{A comparison valid for all intervals at once}
Choosing a single interval in advance would miss a dependence here. Both $H$ and the position of a scale in the list are functions of the sample. We work with a whole nested family before making any selection.
\begin{lemma}[Local comparison]\label{local}
Fix $e,j$ and $0\le m<p$. There is a nonnegative random variable $\epsilon_m$ of mean at most $3/h$ such that
\begin{equation}\label{sim}
 Y_m\le d_s+\epsilon_m\qquad
 \text{for every window scale with } r_s+h\le m.
\end{equation}
\end{lemma}
\begin{proof}
Condition on the sheet and the local dyadic bin $D$ at scale $m$. The local rank is uniform in $D$. If $m<h$ take $\epsilon_m=0$, as no interval qualifies. Otherwise every qualifying interval has at most $2^{m-h}$ ranks. If one crosses an endpoint of $D$, the sample is among the first or last $2^{m-h}$ ranks of $D$. Denote this boundary event by $E$. Its probability is at most $2^{1-h}$.

Consider all nonempty intersections of the sheet with parent bins at the window scales, restricted to those wholly contained in $D$. Denote this family by $\mathcal I$. Two members are nested or disjoint, since restriction to the sheet preserves inclusions and disjointness. For each color $c$ let $f_I(c)$ be its fraction in $I$, and similarly for $D$. At threshold $u\ge0$ take the inclusion-maximal members satisfying
\[
 f_I(c)<2^{-u} f_D(c).
\]
For this fixed color the maximal members are disjoint and cover every member satisfying the inequality. Hence at most $2^{-u} f_D(c)|D|$ sites of color $c$ lie in their union. The unions for different colors may overlap, but each site is counted only for its own color.

For the sampled color $c$ let $W$ be the maximum of zero and
$\log(f_D(c)/f_I(c))$ over $I\in\mathcal I$ containing the sample. Both fractions are then positive. Summing the preceding counts over $c$ gives $\Pr(W>u\mid D,\text{sheet})\le2^{-u}$ and hence conditional mean at most two. Off $E$, taking positive parts in the definitions of $Y_m$ and $d_s$ gives $Y_m-d_s\le W/h$ simultaneously. On $E$ we use $Y_m\le1$. Thus $\epsilon_m=\mathbf1_E+W/h$ works.
\end{proof}

Put $S=p^{-1}\sum_{\text{kept}}d_s$ and
\[
A=\frac1p\left(\sum_{m=0}^{p-1}Y_m
                                  +\sum_{m=p-H}^{p-1}Y_m\right).
\]
\begin{lemma}\label{list}
For fixed $e,j$ we have $\mathbb E(A-S)_+\le9/h$.
\end{lemma}
\begin{proof}
On the event of \eqref{align}, compare $d_{s_i}$ with $Y_{m_i+5h}$ whenever $m_i+5h<p$. The direction of this shift matters. We need the local bin to be large enough to contain the sheet interval except near a boundary. Shifting the full range $[0,p)$ and cutting it off at $p$ misses its first $5h$ indices. Shifting $[p-H,p)$ misses at most $5h$ of its indices, even if $H<5h$. Each missed term costs at most one. Each shifted index occurs at most twice, so \eqref{sim} yields
\[
 A\le S+10h/p+(2/p)\sum_{m<p}\epsilon_m .
\]
On failure use $A\le2$. Taking expectations gives
\[
 \mathbb E(A-S)_+\le 10h/p+6/h+8p^2 2^{-h}\le9/h .
\]
Indeed $10h/p\le10/h^2$, and $8h^9 2^{-h}\le1$ at $64$ and decreases thereafter. This union bound is where we use $p\le h^4$.
\end{proof}

\subsection{Summing over a run of stages}
The list contains $p+H$ terms. To leave only $H$ in the upper bound, we must recover $p$ from the dilution of the sampled color. This happens over many stages at a fixed parent scale.
\begin{lemma}\label{pay}
For the full sampling experiment,
$\mathbb E[\tau(X)S]\le\mathbb E[\tau(X)U]+10/h$.
\end{lemma}
\begin{proof}
There are $p(1+U)$ kept scales. At each,
\[
d_s\le1-(r_s-u_s)/h+(r_s-u_s-h)_+/h .
\]
The last term costs at most $4/h$ in the normalized sum, by Lemma~\ref{class} with $k=2^h$ on the colors in each of the $2p$ sheet intervals. Here we bound the nonnegative error by summing over the entire window before averaging.

\step{One transition.}
Fix $e$ and one path, restoring stage indices. For a fixed $s\ge e$, from one stage to the next,
\[
u_{j+1,s}\le r_{j,s}.
\]
Indeed the path stays in the same $w_j$-sheet, whose keys are unchanged as a set. Write $x$ for the sampled site at the next entry. If $x+kM_{j+1}$ is in the bin, so is $x+kv_{j+1}$, for either sign of $k$, by \eqref{e7} and the two orders. The intermediate position is between the two endpoints in both site and rank order, and distinct $k$ give distinct positions. This injects the new color into that old sheet since $v_{j+1}=w_j$.

Consequently with $G_{j,s}=(u_{j,s}-2h)_+$,
\[
\mathbf{1}_{\text{kept}}(r_{j,s}-u_{j,s})
                              \ge G_{j+1,s}-G_{j,s}.
\]
Indeed $G_{j+1,s}\le(r_{j,s}-2h)_+$. Truncation is $1$-Lipschitz, and on discarded scales $r_{j,s}\le2h$.

\step{Entry and exit.}
For each $e+2p\le s<e+B$, the stages with $s-p<q_j\le s+p$ form a consecutive run entirely in the group. These stages are exactly those whose window contains $s$. Since the jumps are at most $h<2p$, the run is nonempty. At entry $q_j\ge s+p-h$, so \eqref{rect} gives $G=0$. Just after the run there is still a stage since $q_j\ge s-p-h\ge4p$. There $q_j\le s-p$, so $\log M_j\le s-p+3$. The exit index depends only on the gaps and $s$. At that boundary the site is uniform conditional on $e$, and uniform in the bin given its identity. Apply Lemma~\ref{class} with $2^s$ objects and $M_j$ residue classes. The expected positive shortfall of $u_{j,s}$ below $s-\log M_j$ is at most two. Consequently
\[
 \mathbb E[(p-G_{j,s})_+\mid e]\le2h+3+2\le3h.
\] These counts at the exit use the same bin and path, even if the exit is outside the group.

\step{Normalization.}
Multiply by $\tau(X)$, constant on the path, and telescope. For each exit, $\tau(X)G_{j,s}\ge p\tau(X)-(p-G_{j,s})_+$. Thus each run contributes in expectation at least $p\,\mathbb E[\tau(X)\mid e]-3h$, since $0\le\tau\le1$. All unused terms on the left are nonnegative. Divide by $g_eph$ for the uniform stage and the normalization. As
\[
1-5/h\le\frac{B-2p}{g_eh}\le1
\]
by the group count, averaging yields
\[
\mathbb E\!\left[\frac{\tau(X)}{ph}
              \sum_{\text{kept}}(r_s-u_s)\right]
 \ge (1-5/h)\mathbb E\tau(X)-3h/p
 \ge \mathbb E\tau(X)-6/h .
\]
For the upper normalization bound use $g_e h\ge B-h$. For the lower use $g_e h\le h+B/(1-4/h)$, so the ratio is at least $(1-2/p)(1-4/h)/(1+h/B)$. The exit error was bounded without conditioning on $X$.

Subtract the lower bound on the weighted sum from $\mathbb E[\tau(X)(1+U)]$ and allow $4/h$ for the color error. This proves the lemma.
\end{proof}

\subsection{The cubic decrease}
\begin{proof}[Proof of Lemma~\ref{l3.2}]
Conditional on the path and stage, averaging $\Phi(Y)$ amounts to summing $\Phi(Y_m)/p$ over all $m$. Apply the tangent bound of Section~\ref{why} to the first $p-H$ terms and $\Phi(y)\le2\tau(X)y$ to the last $H$. Lemmas~\ref{list} and~\ref{pay} then give
\[
\begin{aligned}
 \mathbb E\Phi(Y)
 &\le \mathbb E[\tau(X)A+(1-U)X^2/4]\\
 &\le \mathbb E[\tau(X)U+(1-U)X^2/4]+19/h\\
 &\le \mathbb E[\Phi(X)-X^3/4]+21/h .
\end{aligned}
\]
The expression in Section~\ref{why} has slope $\tau(X)-X^2/4\in[0,1]$ in $U$, so the last line uses $\mathbb E(U-X)_+\le2/h$. By Lemma~\ref{marg} we can restore both marginals at cost $6/h+2/p$, noting $0\le\Phi(x)-x^3/4\le1$ on $[0,1]$. Since $\mathbb E Z^3\ge(\mathbb E Z)^3\ge\mu^3$, the total error $27/h+2/p$ is below $32/h$, giving \eqref{e9}. For random inputs average this bound and use convexity of the cube on $[0,1]$.
\end{proof}
\section{Sorting the leaves at full comparison cost}\label{sec7}

We will show in Section~\ref{sec8} that column concentration is small on average at the last level. Here we give a single word that uses just this information. A few carefully chosen column shifts control the mean square displacement. To handle small rank differences we shorten an inversion by two chain steps. The resulting extra room supplies a whole column segment even when the original ranks are almost equal.

\subsection{Statement and choice of gaps}\label{sec7.1}

Take $a$ a power of three, $p=\lceil\log a\rceil$ and $\gcd(a,V)=1$ with $L=\lceil\log V\rceil\ge p^3$. Assume $p$ large enough that $K=\lfloor(\log\log p)/8\rfloor\ge8$. Use the padding convention. Suppose the distribution of leaf inputs satisfies
\begin{equation}\label{e29}
\mathbb E Z\le C_*/p .
\end{equation}
The expectation in \eqref{e29} averages first over a site and scale in a fixed array, then over the specified distribution of arrays. 

\begin{lemma}[Leaf word]\label{l7.1}

The following word sorts every input with the two orders. It is independent of the input distribution and under \eqref{e29} satisfies
\begin{equation}\label{e30}
 \mathbb E\mathcal C=O_{C_*}(pL/K).
\end{equation}
\end{lemma}
Set $d=\lceil6p/K\rceil$. A unit modulo $a$ is a residue coprime to $a$. Write $\|x\|$ for distance to the nearest integer.

We need a sparse collection of translations that detects every nonconstant Fourier mode. This is the principle behind random Cayley expanders~\cite{ar}. Here the translations must come from previous gaps. We use $K$ successive doublings of each random direction, which makes the failure probability for one mode exponentially small in $K$. This is what allows only $O(p/K)$ new directions when $K\le p$.

\begin{lemma}[Choice of directions]\label{l7.2}
There is a tuple of $d$ units $r_i$ such that, for every $z\not\equiv0\bmod a$, at least $d/2$ indices satisfy
\begin{equation}\label{e31}
\max_{1\le j\le K}\|2^j z r_i/a\|\ge1/8 .
\end{equation}
Multiplying the entire tuple by a common unit preserves this property.
\end{lemma}
\begin{proof} Take independent uniform units. For fixed $z$, put $M=a/\gcd(a,z)$, a power of three at least three. Reduction of units modulo $a$ to units modulo $M$ has equal fiber sizes, since a lift stays prime to three. Multiplication by $2z/\gcd(a,z)$ permutes the latter units. Thus the fractional part of $2zr_i/a$ is uniform among the $2M/3$ reduced fractions of denominator $M$ in $[0,1)$.

If every test fails, the initial distance is less than $2^{-K-2}$. Indeed the distance doubles as long as it is less than $1/8$, and there are $K-1$ doublings. At most $2M2^{-K-2}$ of the fractions can be this close to zero or one since both endpoints are excluded. The probability of failure is at most $2^{-K}$. For a bad $z$ there is a subset of at least $d/2$ failing indices. The union bound over such subsets and over $z$ gives probability at most $2^{p+d-Kd/2}<1$, since $d\ge6p/K$ and $K\ge8$. Fix the first successful tuple in lexicographic order. Multiplication by a common unit merely permutes the tested $z$. \end{proof}

For $\nu=1,2,\ldots$ use
\[
T_\nu=aV(2/3)^\nu .
\]
While $T=T_\nu\ge10a$, use a band of $2d$ passes. For each $i$ in increasing order take the least integer $q\ge T$ in the residue $+2^{-\nu}r_i$ modulo $a$ and then the least in the negative residue. Inverses of two exist modulo $a$. Each gap is less than $T+a$. For reasoning about predecessors, use the same prescription at $\nu\le0$ without executing it. Those gaps are at least $aV$ and already ordered by Lemma~\ref{l2.2}.

For each gap the previous band supplies an order $q'$ with the same index and sign. It satisfies
\begin{equation}\label{e32}
q'\equiv2q\bmod a,\qquad
        q'\le3T/2+a,\qquad
        2q-q'\ge T/4 .
\end{equation}
Indeed the previous real size is $3/2$ times the present real size, and $T/2-a\ge T/4$ for $T\ge10a$, $a\ge3$. Thus $2q-q'$ is a positive multiple of $a$. These orders survive all intervening passes. There is at least one band by the size of $V$. The last has $T<15a$, since the next real size is below $10a$. It supplies a gap $q<16a$ coprime to $a$. Finish by Lemma~\ref{l2.2} with $D=16a^2$, at price at most $2(2p+7)^2\le18p^2$.

\subsection{A bound on displacement}\label{sec7.2}

The choice of both signs converts each one-sided boundary inequality into an absolute difference bound. The earlier bands then give a bound on variance because every nonconstant frequency is seen by many of those differences.

\begin{lemma}[Displacement and incidence]\label{inc}
Write $R^2=64K(3/2)^{2K}$. At entry to any pass of a band of size $T$, with $\rho(x)$ the rank at site $x$, we have
\begin{equation}\label{disp}
 D=\sum_x(\rho(x)-x)^2\le NR^2 T^2.
\end{equation}
At most $8NR\sqrt{\beta}$ entering chain inversions meet any specified set of $\beta N$ sites.
\end{lemma}
\begin{proof} Let $u_i=2^{-\nu}r_i\bmod a$. For $1\le j\le K$ the preceding bands give orders with residues $\pm2^j u_i$ at distances at most $(3/2)^jT+a\le4(3/2)^K T$. The boundary inequality of Section~\ref{sec2.2} in both directions therefore bounds every $|x_{c+2^j u_i}-x_c|$ by $4(3/2)^KT$.

Fix a cut $t$ and write $x=(x_c(t))_{c=0}^{a-1}$. For $0\le z<a$ the vectors with entries $a^{-1/2}\exp(2\pi\mathrm i zc/a)$ are orthonormal for the usual sum inner product. Orthogonality follows by summing a geometric progression, and $a$ orthonormal vectors in dimension $a$ are a basis. Expand $x$ in this basis with coefficients $\widehat x_z$. A translation by $l$ multiplies the corresponding term by $\exp(2\pi\mathrm i zl/a)$. Squaring the norm and using orthogonality gives
\[
\sum_c|x_{c+l}-x_c|^2
   =\sum_z |\widehat x_z|^2\,|1-\exp(2\pi\mathrm i zl/a)|^2 .
\]
Sum over $l=2^j u_i$ for all $i,j$, retaining multiplicities. The left side is at most $16adK(3/2)^{2K}T^2$. Each nonconstant coefficient has total multiplier at least $(d/2)(2-\sqrt2)$ by \eqref{e31}. Therefore the sum of squared deviations from the mean is at most
\[
\frac{32}{2-\sqrt2}\,a K(3/2)^{2K}T^2 .
\]
\step{From cuts to ranks.}
Let $B_t$ be the sum of the positions of ranks below $t$ and let a star refer to the sorted array. Summing the arithmetic progression of $F_c(t)$ positions starting at $c$ gives
\[
 2aB_t=\sum_c(x_c^2-c^2)-a^2t.
\]
The mean boundary $\bar x=t+(a-1)/2$ is the same for both arrays. Subtraction therefore gives
$2a(B_t-B_t^*)\le\sum_c(x_c-\bar x)^2\le aR^2T^2$.
Site $x$ contributes at $N-1-\rho(x)$ cuts among $0,\ldots,N-1$. Since ranks permute positions,
\[
 2\sum_{t=0}^{N-1}(B_t-B_t^*)=2\sum_x x(x-\rho(x))=D.
\]
This proves \eqref{disp}.

\step{From ranks to incidences.}
An inversion spanning $k$ chain steps has an endpoint displaced by at least $kT/2$. Charge $k$ to one such endpoint. A site has at most two partners per span, so its charge is bounded by
\[
 2\sum_{1\le k\le 2|\rho(x)-x|/T} k\le8|\rho(x)-x|^2/T^2.
\]
It follows that the sum of spans is at most $8D/T^2$. Conversely the $b_x$ inversions incident to $x$ have total span at least $b_x^2/4$, since the $i$th smallest span is at least $i/2$. Counting each span at both ends gives $\sum_x b_x^2\le64D/T^2$. Sum $b_x$ over the specified set and apply Cauchy--Schwarz.
\end{proof}
\subsection{Why shortening is necessary}\label{sec7.3}

The two orders $a,q'$ alone cannot force a large rank difference from a large span. The following example isolates that obstruction without imposing the other band conditions. For example, take $a=23$, $q=231$, $q'=393$. Then $2q-q'=3a$. In the partial order generated by positive steps $a,q'$ the sites $x$ and $x+21q$ are incomparable. Indeed $q\equiv1$ and $q'\equiv2\bmod 23$, so a representation of $21q$ needs at least $22$ copies of $q'$ since $2\cdot22\equiv21\bmod23$. Their total already exceeds $21q$. In a sufficiently long finite array put all strict predecessors of the two sites first in increasing site order, then $x+21q$, then $x$, then the remaining sites in increasing order. This is a legal order of reading the ranks, because the initial set is closed under predecessors and the two sites are incomparable. The inversion now has rank difference one.

The remedy used here is to charge a shorter pair. Either the shortened pair has appreciable rank difference, or \eqref{e32} forces many keys of one column into its small rank interval.

\subsection{Proof of the leaf bound}\label{sec7.4}

\begin{proof}[Proof of Lemma~\ref{l7.1}]

Fix a band of size $T$ and a pass at gap $q$. For an entering inversion $(x,y)$ write $y=x+kq$. Spans $k=1,2$ cost at most $2N$ per pass. For $k\ge3$ the map $(x,y)\mapsto(x,y-2q)$ is injective within the pass. Its image is inverted since $2q$ is ordered by \eqref{e32}.

\step{Large rank differences.}A crossing of two ranks differing by $\Delta$ drops $D$ by $2q\Delta$ by expansion of the two squares. We can realize insertion by just these adjacent chain exchanges. Each shortened inversion of difference at least $T/\sqrt p$ therefore uses at least $2T^2/\sqrt p$ of the displacement at band entry. By \eqref{disp} there are at most $NR^2\sqrt p/2$ such original pairs over the entire band.
Figure~\ref{fig:short} shows the two uses of the old order $q^{\prime}$. It certifies the shorter inversion and places a column segment inside its rank interval.

\step{Pairs charged to a column.}For all remaining pairs the shortened difference is less than $T/\sqrt p$. Between the shortened ranks lie the keys at the sites
\[
y-(2q-q'),\ y-(2q-q')+a,\ \ldots,\ y .
\]
The first site is $y-2q+q'$, so its key is larger than the key at $y-2q$. The sites form an ordered column segment and the last key is below the key at $x$. There are at least $T/(4a)$ of them. Choose the scale
\[
s=s_\nu=\left\lfloor\log (T/p^{1/4})\right\rfloor .
\]
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.93cm,y=1cm,font=\small,>=Stealth]
\draw[ink!50] (0,0)--(12,0);
\draw[sea,very thick,->] (6.1,0)--node[below] {old gap $q'$} (9.72,0);
\draw[sea,thick] (9.8,0)--(12,0);
\foreach \i in {0,...,5}\fill[sea] (9.8+.44*\i,0) circle(2pt);
\foreach \x/\name in {0/x,6/{y-2q},9.8/{y-2q+q'},12/y}{
\fill[ink] (\x,0) circle(2.6pt);\node[above] at (\x,.03) {$\name$};}
\draw[<->,ink] (0,.72)--node[fill=white]{original inversion, $kq$}(12,.72);
\draw[<->,rust,thick] (0,-.67)--node[fill=white]{shorter inversion}(6,-.67);
\draw[<->,sea] (9.8,-.67)--node[below] {$2q-q'$}(12,-.67);
\end{tikzpicture}
\caption{The last segment lies in a single $a$-column. All its ranks exceed the rank at $y-2q$ and are below the rank at $x$. The original inverted pair can have consecutive ranks even when this segment is long.}\label{fig:short}
\end{figure}

\step{Exceptional sites.}
Mark a site if its rank is less than $T/\sqrt p$ above a bin's left endpoint, including equality with that endpoint. There are at most $2T/\sqrt p$ such ranks per bin, a fraction at most $4p^{-1/4}$ since $2^s>T/(2p^{1/4})$. If $x$ is unmarked the entire shortened interval is in one bin. The column fraction $f$ at $y$ then satisfies
\[
 af\ge T/(4\cdot2^s)\ge p^{1/4}/4.
\]
Mark also all sites satisfying this fraction test. All remaining inversions meet the marked set. Let $\beta$ be its fraction at this pass entry.

For $s<L$ let $z_s$ be the mean of $Z$ at the fixed scale $s$ at leaf entry, including the input distribution. Apply Lemma~\ref{tail} from leaf entry to this pass with the same partition at both ends. Uniformity at both times gives
$\mathbb E(\log(af))_+\le pz_s+2$.
This use of the sample is separate for each pass. No simultaneous high-probability assertion about all the bands is needed. The logarithmic threshold is at least $(\log p)/8$. Hence
\[
 \mathbb E\beta\le4p^{-1/4}+8(pz_s+2)/\log p.
\]
\step{Averaging over the bands.}
There are $b_0=\lfloor\log(V/10)/\log(3/2)\rfloor$ bands, between $L$ and $2L$ for our parameters. All $s$ are nonnegative. At most $2p$ bands have $s\ge L$, since they require $T\ge V$ and hence $(3/2)^\nu\le a$. Use $\beta\le1$ there. Each remaining scale occurs at most twice because $(3/2)^2>2$. As $\sum_{s<L}z_s\le LC_*/p$, the mean marked fraction over inputs and the $2db_0$ passes satisfies
\[
 \bar\beta\le 2p/L+4p^{-1/4}+16(C_*+2)/\log p.
\]
Lemma~\ref{inc} and concavity of the square root bound the mean number of remaining inversions per key per pass by $8R\sqrt{\bar\beta}$. All counts have been divided by the individual input length before averaging. Including scans, the short spans, the band charges and the finish gives
\begin{equation}\label{leafcost}
 \mathbb E\mathcal C\le4dL(3+8R\sqrt{\bar\beta})+LR^2\sqrt p+18p^2.
\end{equation}
Finally $R^2\le64K(\log p)^{\log(3/2)/4}=o(\sqrt{\log p})$. Thus $R\sqrt{\bar\beta}=o(1)$ and $KR^2/\sqrt p=o(1)$. With $d\le 7p/K$ and $L\ge p^3$ this proves \eqref{e30}.
\end{proof}

\section{The comparison bound}\label{sec8}\label{sec9}
\subsection{Choosing the depth}
Start with $a_0$ a large power of three, $p_i=\lceil\log a_i\rceil$, $P=p_0$. Alternately take powers of two and three, choosing $a_{i+1}$ least with $p_{i+1}\ge p_i^3$. Thus $p_{i+1}\le p_i^3+2\le p_i^4$. Let $r$ be the least even integer at least $P^2$. At level $i$ the orders are $(a_i,a_{i+1})$. Level zero uses Lemma~\ref{l7.1}. Each higher level uses Section~\ref{sec3} with $b=a_{i-1}$. These words are fixed before seeing any keys.

Fix \emph{one} input at level $r$, padded as in Lemma~\ref{l3.1}. Sample down its actual execution by a uniform stage and then a uniform sheet at each step. Write $\mu_i$ for the mean potential at level $i$. By Lemma~\ref{l3.2},
\[
\mu_{i-1}\le f(\mu_i)+32/p_{i-1},
                    \qquad f(t)=t-t^3/4.
\]
On $[0,1]$ this map is increasing and $1$-Lipschitz. Since $(f(x)-f(y))_+\le(x-y)_+$ on this interval, comparison with $f^{\circ(r-i)}(1)$ shows by induction that errors add, totaling at most $64/P$ since the $p_i$ at least double. Each exact step on $0<t\le1$ increases $1/t^2$ by at least $1/2$, since $(1-u)^{-2}\ge1+2u$ for $u=t^2/4$. Starting at one gives
\[
\mu_0\le(1+r/2)^{-1/2}+64/P=O(1/P).
\]

This explains the choice of depth. The cubic loss reduces the potential to order $r^{-1/2}$, and the errors already allow a term of order $1/P$. Since $\Phi(t)\ge3t/4$, the leaf distribution satisfies \eqref{e29} with $C_*=88$.

\subsection{Cost of the recursion}\label{sec8.3}

Let $T_i$ be the expected price of the call selected at level $i$, divided by $p_i p_{i+1}$. For a simultaneous stage with $w$ equal sheets and child word $W$, the stage price on $N$ keys is exactly
\[
|W|+\frac1N\sum_{r=0}^{w-1} X_r
               =\frac1w\sum_{r=0}^{w-1}
                       \left(|W|+\frac{X_r}{N/w}\right),
\]
where $X_r$ is that sheet's exchange count. Therefore the average used for the potential also computes the mean child price needed here. At level $i$ the number of stages depends only on the parameters and is at most $p_{i+1}/(p_{i-1}-4)$. Multiplying the mean child price by that count and adding the finishing word gives
\begin{equation}\label{e37}
T_i\le \frac{p_{i-1}}{p_{i-1}-4}T_{i-1}
                        +72\frac{p_i}{p_{i+1}} .
\end{equation}
The growth condition implies $p_{i+1}\ge2p_i$, so $\sum_i1/p_i\le2/P$ and $\sum_i p_i/p_{i+1}\le\sum_i p_i^{-2}\le2/P^2$. Also $(1-4/p_i)^{-1}\le\exp(8/p_i)$, since $4/p_i\le1/2$ and $1/(1-x)\le1+2x\le\exp(2x)$ on this range. Every product of factors in \eqref{e37} is at most $\exp(16/P)\le2$. Iterating gives
\[
T_{r}\le \exp(16/P)T_0+288/P^2 .
\]
The root input was fixed. By Lemma~\ref{l7.1}, $T_0=O(1/K)$ with $K=\lfloor(\log\log P)/8\rfloor$, so $T_r=O(1/K)$ uniformly. Lemma~\ref{l3.1} removes padding. As $r$ is even, $A=a_r$ is a power of three and $B=a_{r+1}$ a power of two. Since $p_r p_{r+1}\le4\log A\log B$, taking $P$ large proves Theorem~\ref{two}.
\subsection{Tiling by the same word}\label{sec9.1}

Choose the word of Theorem~\ref{two}. On an arbitrary array of $n$ keys visit the distinct integers $Q=A^iB^j<n$ for $i,j\ge0$ in decreasing order. For each $Q$ run the word with gaps multiplied by $Q$. Each residue modulo $Q$ already has the two local orders. They follow from the earlier global orders at $AQ$ and $BQ$ when these are below $n$, and from vacuity otherwise. Every call establishes the order at $Q$. Persistence and the final $Q=1$ prove correctness.

\subsection{An explicit asymptotic saving}
For sufficiently large $n$ take the largest allowed $P$ with $P^2\le\log^{(3)}n/4$. Successive choices of $P$ differ by at most two. Each step $p_{i+1}\le p_i^4$ adds at most two to $\log\log p_i$. Since $r<P^2+2$, we have
\[
\log\log p_{r+1}\le 2(r+1)+\log\log P\le\log^{(3)} n,
\]
so $A,B\le n$. For smaller lengths use Pratt's list. The number of calls for large $n$ is at most
\[
 (1+\log n/\log A)(1+\log n/\log B)\le
 4(\log n)^2/(\log A\log B).
\]
The residue classes in a call need not be equal in size. Summing the uniform price bound times their respective lengths gives $O(n\log A\log B/K)$ comparisons per call. As $P=\Theta(\sqrt{\log^{(3)}n})$, we have $K=\Theta(\log^{(5)}n)$. This proves Theorem~\ref{main}.\hfill$\square$

For a finite check, the ancillary file \texttt{anc/verify\_shellsort.py} computes the joint distribution in Lemma~\ref{l2.5} by exact midpoint counts and compares it with straight insertion on small arrays. It also checks the displacement identity, the maximal-interval estimate and the repeated list. These computations are independent of the asymptotic estimates.

The fifth logarithm comes from two choices. Fitting the recursion below $n$ allows the leaf parameter $P$ to be a power of $\log^{(3)} n$. The Fourier bound grows exponentially in $K$, whereas the incidence estimate allows a power of $\log P$. Thus we choose $K$ of order $\log\log P$. Neither restriction gives a lower bound on the cost of other gap lists.

Two questions remain. Can one reach the lower-bound order $n(\log n/\log\log n)^2$ with a fixed list? Can one obtain any unbounded saving over Pratt's bound when the gaps must decrease? Sorting the constructed list into decreasing order would change the input to every subsequent call. In particular the injection in Lemma~\ref{pay} uses a whole stage of passes at multiples of the same spacing.
\section*{AI disclosure}
The author found the initial proof by collaborating with several large language models through a research harness, then refined the argument for this paper.

\end{document}